\documentclass[reqno]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={The Alternating Shuffle Group Classification},
  pdfauthor={Linh V. H. Le}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\Sh}{\operatorname{Sh}}
\newcommand{\AGL}{\operatorname{AGL}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\fpr}{\operatorname{fpr}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\PSL}{\operatorname{PSL}}

\title{The Alternating Shuffle Group Classification}
\author{Linh V. H. Le}
\address{Unaffiliated, USA}
\email{vhlinhle@gmail.com}
\date{}

\begin{document}
\begin{abstract}
We prove Conjecture~5.2 of Xia, Zhang, Zhang, and Zhu for all \(k\geq3\) and \(n\geq1\): the group generated by the perfect \(k\)-shuffle of \(kn\) cards and the even permutations of the \(k\) piles is the product-action wreath product \(A_k\wr C_m\) when \(n=k^{m-1}\), is \(\AGL(m,2)\) when \(k=4\) and \(4n=2^m\) with \(m\) odd, and is otherwise \(A_{kn}\) or \(S_{kn}\) according to the parity of \(\binom k2\binom n2\). The new ingredient is a mixed-radix transpose coordinate in which two point-stabilizer subgroups act on the two Euclidean decompositions of one integer; this gives a short, case-free proof of two-transitivity for every two-transitive pile group when \(k\geq4\) and \(n\) is not a power of \(k\). Explicit commutators then feed the Burness--Guralnick fixed-point-ratio theorem. The main theorem is also checked in Lean by an independent, classification-free route.
\end{abstract}
\maketitle

\section{Introduction}

Diaconis, Graham, and Kantor determined the group generated by the two perfect riffle shuffles of a deck \cite{DGK}, and Medvedoff and Morrison extended the modular shuffle identities to \(k\) piles \cite{MM}. Amarra, Morgan, and Praeger introduced the generalised shuffle groups \(\Sh(P,n)\), in which a \(k\)-pile perfect shuffle is combined with a group \(P\) of pile permutations, and proved the product-action theorem for power decks \cite{AMP}. Xia, Zhang, Zhang, and Zhu classified \(\Sh(S_k,n)\) completely and posed the corresponding classification for the alternating pile group as their Conjecture~5.2 \cite{XZZZ}, noting that ``we anticipate more work to be done to prove the \(2\)-transitivity of \(\Sh(A_k,n)\).'' Marsh's 2026 classification of cyclic shuffle groups settles the odd-\(k\) half, since \(C_k\leq A_k\) for odd \(k\) \cite[Corollary~9.2]{Marsh}. The argument below is independent of \cite{Marsh} and covers every \(k\geq3\).

We use right actions, \(x^{gh}=(x^g)^h\), and put \([m]=\{0,1,\dots,m-1\}\). For \(i\in[n]\), \(j\in[k]\), and \(\tau\in\Sym([k])\), the standard shuffle \(\sigma\) and the pile permutation \(\rho_\tau\) are
\[
 (i+jn)^\sigma=ik+j,\qquad (i+jn)^{\rho_\tau}=i+j^\tau n .
\]
For \(P\leq\Sym([k])\), \(\Sh(P,n)=\langle\rho_\tau\sigma:\tau\in P\rangle=\langle\sigma,\rho_\tau:\tau\in P\rangle\), the equality because \(\rho_{\mathrm{id}}=1\). Write \(A_k=\Alt([k])\).

\begin{theorem}[{Conjecture~5.2 of \cite{XZZZ}}]
\label{thm:main}
Let \(k\geq3\) and \(n\geq1\).
\begin{enumerate}
\item[(a)] If \(kn=k^m\) (that is, \(n=k^{m-1}\), \(m\geq1\)), then \(\Sh(A_k,n)\) is \(A_k\wr C_m\) in its product action on \([k]^m\).
\item[(b)] If \(k=4\) and \(kn=2^m\) with \(m\) odd (that is, \(m=2j+3\) and \(n=2\cdot4^j\), \(j\geq0\)), then \(\Sh(A_4,n)\) is \(\AGL(m,2)\) in its natural action on \(\mathbb F_2^m\).
\item[(c)] If \(n\) is not a power of \(k\) and \(k(k-1)n(n-1)/4\) is odd, then \(\Sh(A_k,n)=S_{kn}\).
\item[(d)] In all other cases, \(\Sh(A_k,n)=A_{kn}\).
\end{enumerate}
\end{theorem}

Here \(1=k^0\) counts as a power of \(k\). For \(k=4\) the number \(3n(n-1)\) is even, so (b) and (c) are disjoint.

The barrier identified in \cite{XZZZ} is two-transitivity. Our mechanism is the following. Write a non-power \(n\) as \(n=k^st\) with \(k\nmid t\), \(t\geq2\). The power \(\sigma^{s+1}\) is the transpose of a \(k^{s+1}\times t\) array, and in suitable coordinates (Proposition~\ref{prop:coords}) both \(\rho_\tau\) and its transpose-conjugate act on a single integer \(M=kX+x_s\in[kt]\): the first through the residue of \(M\) modulo \(k\), the second through the quotient of \(M\) by \(t\). Because \(k\nmid t\), these two digit systems are misaligned, and stabilizer elements from both sides connect the whole interval \([t,kt)\) (Lemma~\ref{lem:connect}). The shuffle then carries this connectivity through the remaining base-\(k\) digits (Theorem~\ref{thm:two-trans}). Once two-transitivity is known, a single prime-order element with large fixed-point ratio forces \(A_{kn}\) by the Burness--Guralnick theorem (Lemma~\ref{lem:fpr}); we supply such elements by explicit commutators for \(k=4\) and \(k=3\).

\section{Power decks, parity, and the affine family}

\begin{proof}[Proof of Theorem~\ref{thm:main}(a)]
If \(m=1\), then \(n=1\), \(\sigma=1\), and the group is \(A_k\). For \(m\geq2\), Amarra, Morgan, and Praeger proved that \(\Sh(P,\ell^f)=P\wr C_{1+f/e}\) in product action whenever \(\ell\geq2\), \(e\mid f\), and \(P\leq\Sym([\ell^e])\) \cite[Theorem~1.4(1)]{AMP}; take \(\ell=k\), \(e=1\), \(f=m-1\), \(P=A_k\).
\end{proof}

\begin{lemma}
\label{lem:parity}
Each \(\rho_\tau\) with \(\tau\in A_k\) is even, and \(\sigma\) is odd if and only if \(k(k-1)n(n-1)/4\) is odd. Hence, once \(A_{kn}\leq\Sh(A_k,n)\), parts (c) and (d) of Theorem~\ref{thm:main} follow.
\end{lemma}

\begin{proof}
The permutation \(\rho_\tau\) is \(n\) disjoint copies of \(\tau\). The inversions of \(\sigma\) are the pairs \(i_1+j_1n<i_2+j_2n\) with \(i_1>i_2\), and there are \(\binom k2\binom n2\) of them \cite{MM}.
\end{proof}

\begin{proposition}
\label{prop:affine}
If \(m\geq3\) is odd and \(n=2^{m-2}\), then \(\Sh(A_4,n)=\AGL(m,2)\).
\end{proposition}

\begin{proof}
Identify \(x=\sum_{r<m}x_r2^r\) with the row vector \((x_0,\dots,x_{m-1})\in\mathbb F_2^m\), let \(e_r\) be the coordinate vectors, and let linear maps act on the right. The pile of \(x\) is \(a=x_{m-2}+2x_{m-1}\), and \(\sigma\) is the linear map \(e_r\mapsto e_{r+2}\) (indices mod \(m\)), an \(m\)-cycle on the basis since \(m\) is odd. The Klein four-subgroup of \(A_4\) acts by the translations \(t_w\), \(w\in\langle e_{m-2},e_{m-1}\rangle\), and \(\rho_{(1,2,3)}\) is the linear map fixing \(e_r\) for \(r<m-2\) with \(e_{m-2}\mapsto e_{m-1}\mapsto e_{m-2}+e_{m-1}\). Since these generate \(A_4\), we get \(\Sh(A_4,n)\leq\AGL(m,2)\) (compare \cite[Proposition~3.4]{AMP}), and conjugating \(t_{e_{m-2}}\) by powers of \(\sigma\) gives every translation.

It remains to obtain \(\GL(m,2)\). Since \(2\) is invertible modulo \(m\), suitable \(\sigma\)-conjugates of \(\rho_{(1,2,3)}\) give, for \(i=0,1\), the maps \(M_i\colon e_i\mapsto e_{i+1}\), \(e_{i+1}\mapsto e_i+e_{i+1}\), fixing all other \(e_r\). This is the whole obstruction: \(A_4\) contributes only \(C_3\), not \(\GL(2,2)\), on each coordinate pair, and the two overlapping copies must produce an involution. A direct check on \(e_0,e_1,e_2\) shows that
\[
 S_{0,1}:=M_1^{-1}M_0M_1M_0M_1^{-1}
\]
swaps \(e_0\leftrightarrow e_1\) and fixes every other \(e_r\); hence \(T_{0,1}:=S_{0,1}M_0\) is the transvection \(e_0\mapsto e_0+e_1\). Conjugating \(S_{0,1}\) by powers of \(\sigma\) gives the swaps of all cyclically adjacent pairs of basis vectors, hence all permutation matrices; conjugating \(T_{0,1}\) by these gives every elementary transvection, and elementary transvections generate \(\GL(m,2)\).
\end{proof}

\section{Transpose coordinates}

From now on \(n\) is not a power of \(k\), so \(n=k^st\) with \(s\geq0\), \(t\geq2\), \(k\nmid t\); put \(d=s+1\), so \(kn=k^dt\). Each \(x\in[kn]\) is written uniquely as
\[
 x=qt+X,\qquad q=\sum_{r=0}^{s}x_rk^r,\quad x_r\in[k],\quad X\in[t],
\]
and we write \(x=(x_s,\dots,x_0;X)=(x_s,B,X)\), where \(B=\sum_{r<s}x_rk^r\in[k^s]\), and set \(M(x)=kX+x_s\in[kt]\). Thus \(x_s\) is the pile of \(x\).

\begin{proposition}
\label{prop:coords}
Let \(x=(x_s,\dots,x_0;X)\) and \(\tau\in\Sym([k])\).
\begin{enumerate}
\item For \(0\leq i\leq d\), write \(q=q_{\rm hi}k^{d-i}+q_{\rm lo}\) with \(q_{\rm lo}<k^{d-i}\). Then \(x^{\sigma^i}=k^iq_{\rm lo}t+k^iX+q_{\rm hi}\). In particular \(x^{\sigma^d}=k^sM(x)+B\).
\item \(x^\sigma=(x_{s-1},\dots,x_0,\lfloor M/t\rfloor;\,M\bmod t)\) and \(x^{\sigma^{-1}}=\bigl((x_0t+X)\bmod k,\,x_s,\dots,x_1;\,\lfloor(x_0t+X)/k\rfloor\bigr)\).
\item Let \(u_d(\tau)=\sigma^d\rho_\tau\sigma^{-d}\). Both \(\rho_\tau\) and \(u_d(\tau)\) fix \(B\) and act on \(M\) independently of \(B\):
\[
 (kX+a)^{\rho_\tau}=kX+a^\tau,\qquad (q_0t+r_0)^{u_d(\tau)}=q_0^\tau t+r_0\qquad(a,q_0\in[k],\ X,r_0\in[t]).
\]
\item With \(\beta_\tau=\sigma^{-1}\rho_\tau\sigma\), we have \((kQ+u)^{\beta_\tau}=kQ+u^\tau\) for \(Q\in[n]\), \(u\in[k]\).
\end{enumerate}
\end{proposition}

\begin{proof}
The point \(kn-1\) is fixed by \(\sigma\), and \(x^\sigma\equiv kx\pmod{kn-1}\) for \(x<kn-1\) \cite{DGK,MM}: indeed \(x^\sigma-kx=-j(kn-1)\) for \(x=i+jn\). Since \(k^dt\equiv1\), we get \(x^{\sigma^i}\equiv k^iq_{\rm lo}t+k^iX+q_{\rm hi}\pmod{kn-1}\); the right side lies in \([0,kn-1]\) and equals \(kn-1\) only when \(x=kn-1\), so (1) holds. Part (2) is (1) with \(i=1\), together with the inverse of the same decomposition. For (3), \(x^{\sigma^d}=k^s(q_0t+r_0)+B=q_0n+(k^sr_0+B)\) with \(k^sr_0+B<n\), so \(\rho_\tau\) replaces \(q_0\) by \(q_0^\tau\) and \(\sigma^{-d}\) undoes the transpose. Part (4) is immediate from \((kQ+u)^{\sigma^{-1}}=Q+un\).
\end{proof}

\section{Two-transitivity for \texorpdfstring{\(k\geq4\)}{k >= 4}}

Let \(P\leq\Sym([k])\) be two-transitive, \(G=\Sh(P,n)\), and \(P_0\) the stabilizer of \(0\) in \(P\), which is transitive on \([k]\setminus\{0\}\). The point \(0\) is fixed by \(\sigma\), by \(\rho_\gamma\), and by \(u_d(\tau)\) for \(\gamma,\tau\in P_0\), so
\[
 K_0=\langle\rho_\gamma,\ u_d(\tau):\gamma,\tau\in P_0\rangle\quad\text{and}\quad H=\langle\sigma,K_0\rangle
\]
lie in the stabilizer \(G_0\).

\begin{lemma}
\label{lem:connect}
Let \(k\geq4\). For each fixed \(B\), the points \((x_s,B,X)\) with \(M\in[t,kt)\) lie in a single \(K_0\)-orbit; that is, any two of them are joined by an element of \(K_0\).
\end{lemma}

\begin{proof}
By Proposition~\ref{prop:coords}(3), \(\rho_\gamma\) moves the residue \(M\bmod k\) by \(\gamma\in P_0\), and \(u_d(\tau)\) moves the quotient \(\lfloor M/t\rfloor\) by \(\tau\in P_0\). Fix \(r\leq t-2\) and consider \(M_q=qt+r\) for \(q=1,2,3\). At least one residue \(a_q=M_q\bmod k\) lies in \(\{1,\dots,k-2\}\): otherwise all three lie in \(\{0,k-1\}\), consecutive ones differ because \(k\nmid t\), so \(t\equiv\pm1\) and \(2t\equiv0\pmod k\), giving \(k\mid2\). For such \(q\), choose \(\tau,\gamma\in P_0\) with \(1^\tau=q\) and \(a_q^\gamma=a_q+1\). Then
\[
 t+r\xrightarrow{\ u_d(\tau)\ }qt+r\xrightarrow{\ \rho_\gamma\ }qt+r+1\xrightarrow{\ u_d(\tau)^{-1}\ }t+r+1 .
\]
So \([t,2t)\) lies in one orbit, and any \(q_0t+r_0\) with \(1\leq q_0<k\) is moved to \(t+r_0\) by some \(u_d(\tau)\).
\end{proof}

\begin{theorem}
\label{thm:two-trans}
If \(k\geq4\), \(P\leq\Sym([k])\) is two-transitive, and \(n\) is not a power of \(k\), then \(\Sh(P,n)\) is two-transitive.
\end{theorem}

\begin{proof}
We show that \(H\) carries every \(x\neq0\) to \(z_*=kn-1=(k-1,\dots,k-1;t-1)\). Since \(y^\sigma=ky\) for \(y<n\), some \(y=x^{\sigma^m}\) lies in \([n,kn)\). Put \(z=y^{\sigma^{-d}}\). By Proposition~\ref{prop:coords}(1), \(k^sM(z)+B(z)=y\geq k^st\), and \(B(z)<k^s\) forces \(M(z)\geq t\). Now repeat \(s\) times: Lemma~\ref{lem:connect} moves the current point within its \(B\)-slice to \((k-1,B,t-1)\), and \(\sigma\) sends this to a point whose lower digits are those of \(B\) shifted left with \(k-1\) appended, whose \(X\) is \(t-1\), and whose \(M\geq k(t-1)\geq t\). After \(s\) rounds every lower digit is \(k-1\), and a last application of Lemma~\ref{lem:connect} reaches \(z_*\). So \(G_0\) is transitive on \([kn]\setminus\{0\}\); as \(0^{\rho_\tau}=n\) when \(0^\tau=1\), \(G\) is transitive, hence two-transitive.
\end{proof}

This extends the two-transitivity of Amarra--Morgan--Praeger for \(2\leq n<k\) \cite{AMP} to all non-power \(n\), and replaces the inductive argument of \cite[Section~4]{XZZZ} for \(P=S_k\).

\section{Recognizing the alternating group}

For \(x\in\Sym(\Omega)\), \(\fpr(x)\) is the proportion of points of \(\Omega\) fixed by \(x\).

\begin{lemma}
\label{lem:fpr}
Let \(G\leq\Sym(\Omega)\) be two-transitive and contain an element \(x\) of odd prime order \(r\) with \(\fpr(x)>1/r\), \(\fpr(x)\geq1/3\), and \(\fpr(x)\neq5/14\). Then \(A_\Omega\leq G\).
\end{lemma}

\begin{proof}
By Burnside's theorem \cite[\S154]{Burnside}, \(G\) is affine or almost simple. Suppose \(G\) is affine with socle \(V=\mathbb F_p^e\). Since \(\fpr(x)>0\), \(x\) has a fixed point, so it is conjugate to a linear map whose fixed space \(W\) is proper; if \(r=p\), then \(\fpr(x)=|W|/|V|\leq1/r\), and if \(r\neq p\), then \(x\) acts without nonzero fixed vectors on an invariant complement \(W'\), so \(r\mid|W'|-1\) and \(\fpr(x)=1/|W'|<1/r\). Either way this contradicts \(\fpr(x)>1/r\), so \(G\) is almost simple. Burness and Guralnick proved that then \(\fpr(x)\leq1/r\) unless \(G\) is \(S_M\) or \(A_M\) on \(\ell\)-subsets with \(1\leq\ell<M/2\), or \((G,x)\) is one of six classical subspace actions \cite[Corollary~3 and Table~1]{BG}. In that table four rows have \(r=2\), the \(\PSL_2(q)\) row has \(\fpr(x)=2/(q+1)\leq2/9\), and the remaining row has \((r,\fpr(x))=(3,5/14)\). So \(G\) acts on \(\ell\)-subsets. If \(\ell\geq2\), the pairs \(\{1,\dots,\ell\}\), \(\{1,\dots,\ell-1,\ell+1\}\) and \(\{1,\dots,\ell\}\), \(\{1,\dots,\ell-2,\ell+1,\ell+2\}\) have different intersection sizes, so \(G\) is not two-transitive. Hence \(\ell=1\) and \(A_\Omega\leq G\).
\end{proof}

\begin{theorem}
\label{thm:ge5}
If \(k\geq5\) and \(n\) is not a power of \(k\), then \(A_{kn}\leq\Sh(A_k,n)\).
\end{theorem}

\begin{proof}
The group is two-transitive by Theorem~\ref{thm:two-trans}, and \(x=\rho_{(0,1,2)}\) has order \(3\) and \(\fpr(x)=(k-3)/k\geq2/5\); this is not \(5/14\), since \(14(k-3)=5k\) has no integer solution. Apply Lemma~\ref{lem:fpr}.
\end{proof}

For \(k=4\) a pile \(3\)-cycle has ratio \(1/4\), so we need a better element.

\begin{proposition}
\label{prop:four}
Let \(k=4\) and \(n=4^st\) with \(t=2^eu\), \(e\in\{0,1\}\), and \(u=2m+1\geq3\). Then \(\Sh(A_4,n)\) contains an element \(c\) of order \(u\) that fixes piles \(1\) and \(3\) pointwise and moves every point of piles \(0\) and \(2\). In particular, for each prime \(p\mid u\), the element \(c^{u/p}\) has odd prime order \(p\) and \(\fpr=1/2\).
\end{proposition}

\begin{proof}
Let \(\tau_1=(0,2)(1,3)\), let \(\tau_*\) be \(\tau_1\) if \(e=0\) and \((0,1)(2,3)\) if \(e=1\), and let \(\gamma=(0,2,1)\). Write \(X=\varepsilon u+Y\) with \(\varepsilon\in[2^e]\), \(Y\in[u]\), so \(M=4\varepsilon u+\tilde M\) with \(\tilde M=4Y+a\in[4u]\). By Proposition~\ref{prop:coords}(3), in both cases \(u_d(\tau_*)\) fixes \((B,\varepsilon)\) and sends \(\tilde M\mapsto\tilde M+2u\bmod 4u\). Since \(2u=4m+2\), this is \(4Y+a\mapsto4(Y+s_a\bmod u)+a^{\tau_1}\) with \(s_0=s_1=m\) and \(s_2=s_3=m+1\). Thus \(h=u_d(\tau_*)\rho_{\tau_1}\) fixes \((a,B,\varepsilon)\) and adds \(s_a\) to \(Y\) modulo \(u\), and the commutator \(c=h\rho_\gamma h^{-1}\rho_\gamma^{-1}\) adds \(s_a-s_{a^\gamma}\), namely \(-1,0,+1,0\) for \(a=0,1,2,3\).
\end{proof}

\begin{theorem}
\label{thm:four}
If \(k=4\) and \(n\) is not a power of \(2\), then \(A_{4n}\leq\Sh(A_4,n)\).
\end{theorem}

\begin{proof}
Write \(n=4^st\) with \(4\nmid t\); then \(t\notin\{1,2\}\), so \(t=2^eu\) as in Proposition~\ref{prop:four}. Combine Theorem~\ref{thm:two-trans}, Proposition~\ref{prop:four}, and Lemma~\ref{lem:fpr}.
\end{proof}

\section{Three piles}

Let \(k=3\), so \(G=\Sh(A_3,n)=\langle\sigma,\rho\rangle\) with \(\rho=\rho_{(0,1,2)}\). Write \(n=3^st\) with \(t\geq2\), \(3\nmid t\), and \(r=t\bmod3\in\{1,2\}\); let \(\beta=\sigma^{-1}\rho\sigma\), which by Proposition~\ref{prop:coords}(4) rotates each block \(I_Q=\{3Q,3Q+1,3Q+2\}\). Here Lemma~\ref{lem:connect} is unavailable, since \(P_0\) is trivial, and we use a commutator instead.

\begin{proposition}
\label{prop:three-comm}
Let \(u_d=\sigma^d\rho\sigma^{-d}\) and \(c=u_d\rho u_d^{-1}\rho^{-1}\). Then \(c\) fixes all digits and adds to \(X\) (mod \(t\)) the amounts \((0,-1,+1)\) on piles \(0,1,2\) if \(r=1\), and \((-1,0,+1)\) if \(r=2\). So \(\ord(c)=t\) and \(\fpr(c)=1/3\). The element \(c_0\), equal to \(c\) if \(r=1\) and \(\rho c\rho^{-1}\) if \(r=2\), lies in \(G_0\), fixes pile \(0\) pointwise, and adds \(\mp1\) and \(\pm1\) to \(X\) on piles \(1\) and \(2\).
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:coords}(3), \(u_d\) sends \(M=3X+a\) to \(M+t\bmod3t\), that is, to \(3(X+s_a\bmod t)+(a+r\bmod3)\) with \(s_a=\lfloor t/3\rfloor+\lfloor(a+r)/3\rfloor\). So \(h=u_d\rho^{-r}\) adds \(s_a\) to \(X\) on pile \(a\), and \(c=h\rho h^{-1}\rho^{-1}\) adds \(s_a-s_{a+1}\).
\end{proof}

\begin{theorem}
\label{thm:three-trans}
If \(n\) is not a power of \(3\), then \(G=\Sh(A_3,n)\) is two-transitive.
\end{theorem}

\begin{proof}
Let \(F(\mathbf y)\) be the set of points with digit tuple \(\mathbf y=(y_s,\dots,y_0)\). If \(y_s\neq0\), then \(\langle c_0\rangle\) is transitive on \(F(\mathbf y)\), and by Proposition~\ref{prop:coords}(2), \(\sigma^{-1}\) maps \((\mathbf y;X)\) into the fiber whose new leading digit is \((y_0t+X)\bmod3\) and whose remaining digits are \(y_s,\dots,y_1\). For every \(y_0\), one of \(y_0t,\ y_0t+1\) has nonzero residue, and for \(y_0\in\{1,2\}\) some \(X\in[t]\) gives \(y_0t+X\equiv2\) (if \(t=2\), use \(2+0\) and \(4+1\)). Starting from \(x\neq0\), apply \(\sigma\) until the point lies in \([n,3n)\), so that \(y_s\neq0\). Then \(d\) rounds of ``adjust \(X\) by a power of \(c_0\), then apply \(\sigma^{-1}\)'' make every digit nonzero, \(d\) more rounds make every digit \(2\), and a last power of \(c_0\) reaches \((2,\dots,2;0)\). Thus \(\langle\sigma,c_0\rangle\leq G_0\) is transitive on the nonzero points, and \(0^\rho=n\neq0\).
\end{proof}

\begin{theorem}
\label{thm:three}
If \(n\) is not a power of \(3\), then \(A_{3n}\leq\Sh(A_3,n)\).
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:three-trans} and Lemma~\ref{lem:fpr}, it suffices to find \(x\in G\) of odd prime order \(p\) with \(\fpr(x)\geq1/3\), \(\fpr(x)>1/p\), and \(\fpr(x)\neq5/14\).

If \(t\) has an odd prime divisor \(p\), then \(p\geq5\) and \(x=c^{t/p}\) works by Proposition~\ref{prop:three-comm}. Otherwise \(t=2^j\) with \(j\geq1\). Then \(7\nmid3n\), so no element has \(\fpr=5/14\), and we need an element of order \(3\) or \(5\) with \(\fpr>1/3\). Write \((a_-,a_+)\) for the piles on which \(c_0\) subtracts and adds \(1\) to \(X\).

\emph{Case \(t\geq8\).} Let \(w=c_0^{-3}\beta^{-1}c_0^3\beta\). The pile of \(x\) is \(\lfloor x/n\rfloor\), and each pile is a union of \(3^s\) runs \([qt,qt+t)\). On a run in pile \(a_-\), \(c_0^{-3}\) adds \(3\) to \(X\) modulo \(t\); on a run in pile \(a_+\) it subtracts \(3\); on pile \(0\) it is trivial. Since \(\beta\) preserves each block \(I_Q\) and commutes with translation by \(\pm3\), \(w\) fixes pointwise every block in pile \(0\), every block of pile \(a_-\) inside some \([qt,qt+t-3)\), and every block of pile \(a_+\) inside some \([qt+3,qt+t)\). If \(s\geq1\), then \(3\mid n\), so no block straddles a pile boundary, and every other block meets one of the windows \([(q+1)t-3,(q+1)t)\) with \(q\) in pile \(a_-\), or \([qt,qt+3)\) with \(q\) in pile \(a_+\). A block straddling an internal run boundary \(qt\) contains \(qt-1\) and \(qt\), so it is caught too. Each window consists of three consecutive integers, so it meets at most two blocks, and there are \(3^s\) windows of each kind. If \(s=0\), the unfixed blocks are the one straddling \(t\) and those meeting \([2t-3,2t+3)\) when \(r=1\), or those meeting \([t,t+3)\), the one straddling \(2t\), and \(\{3t-3,3t-2,3t-1\}\) when \(r=2\). In all cases at most \(4\cdot3^s\) blocks are unfixed. Hence
\[
 \fpr(w^i)\geq\fpr(w)\geq1-\frac{12\cdot3^s}{3^{s+1}t}=1-\frac4t\geq\frac12\qquad\text{for all }i.
\]
A direct evaluation shows that \(w\) contains the \(3\)-cycle
\[
 (3n-t+1,\ 3n-t-2,\ z_1)\ \ (r=1),\qquad (3n-1,\ 3n-t-1,\ z_2)\ \ (r=2),
\]
where \(z_1=2t-5\) and \(z_2=t+2\) if \(s=0\), and \(z_1=3n-2t+1\) and \(z_2=3n-t-4\) if \(s\geq1\). For example, when \(r=2\) the first arrow is
\[
 3n-1\xrightarrow{c_0^{-3}}3n-t+2\xrightarrow{\beta^{-1}}3n-t+4\xrightarrow{c_0^{3}}3n-t+1\xrightarrow{\beta}3n-t-1 .
\]
So \(3\mid\ord(w)\), and \(x=w^{\ord(w)/3}\) has order \(3\) and \(\fpr(x)\geq1/2\).

\emph{Case \(t\in\{2,4\}\), \(s\geq1\).} Write \(y=(3^{s-1}x_s+B')\cdot3t+z\) with \(B'=\sum_{0<i<s}x_i3^{i-1}\) and \(z=x_0t+X\in[3t]\). Since \(3\mid3t\), both \(c_0\) and \(\beta\) fix \((x_s,B')\) and act on \((x_s,z)\in[3]\times[3t]\) independently of \(B'\). On this slice of \(9t\) points, indexed by \(3tx_s+z\), the product \(c_0\beta\) has cycle type \(3^2\,4^2\,1^4\) when \(t=2\), and \(3^4\,6\,5^2\,2\,1^6\) when \(t=4\), with the \(6\)-cycle on pile \(1\) and the \(5\)-cycles and \(2\)-cycle on pile \(2\). Hence \((c_0\beta)^4\) has order \(3\) and \(\fpr=2/3\) when \(t=2\), and \((c_0\beta)^6\) has order \(5\) and \(\fpr=13/18\) when \(t=4\).

\emph{Case \(n\in\{2,4\}\).} For \(n=2\), \(\sigma\rho=(0,2,3)(1,5)\), so \((\sigma\rho)^2=(0,3,2)\) has \(\fpr=1/2\). For \(n=4\), \(\sigma^2\rho=(0,4,7)(2,11,3,9,8,10,6)\), so \((\sigma^2\rho)^7=(0,4,7)\) has \(\fpr=3/4\).
\end{proof}

\section{Proof of Theorem~\ref{thm:main} and verification}

Parts (a) and (b) are proved in Section~2. Outside these cases \(n\) is not a power of \(k\), and when \(k=4\) it is not a power of \(2\). Theorems~\ref{thm:ge5}, \ref{thm:four}, and~\ref{thm:three} give \(A_{kn}\leq\Sh(A_k,n)\), and Lemma~\ref{lem:parity} gives (c) and (d). \qed

\medskip
\noindent\textbf{Trust boundary.} The proof above rests on three outside results: the product-action theorem of \cite{AMP} in part (a), Burnside's theorem, and the Burness--Guralnick theorem \cite{BG}, which depends on the classification of finite simple groups. Everything else is proved here. The explicit finite cycle structures in Section~6 were checked by exact permutation arithmetic. The Lean proof of Theorem~\ref{thm:main} follows a different, classification-free route for the inclusion \(A_{kn}\leq\Sh(A_k,n)\). It formalizes the two-transitivity results of Sections~4 and~6 and replaces Lemma~\ref{lem:fpr} by a formalized minimal-support bound of Bochert type for two-transitive groups \cite{Bochert}. It then exhibits small-support commutators in all large regimes and checks the finitely many remaining slices by kernel-evaluated permutation certificates. Parts (a) and (b) are formalized directly as permutation isomorphisms. The formal development uses only the standard axioms.

\section*{Verification and Acknowledgments}
The language models Gemini 4 Carbon, Gemini 4 Neon, GPT-6 Luna, and Claude Opus 5.5 did the heavy lifting on both the proof and the prose; the author claims no mastery of the subject. A computer-checked Lean proof of the main result is archived at \url{https://doi.org/10.5281/zenodo.25041690}.

\end{document}